\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{xcolor,hyperref}
\usepackage{url}
\definecolor{labblue}{HTML}{214761}
\definecolor{labteal}{HTML}{2D6F73}
\hypersetup{colorlinks=true,linkcolor=labblue,citecolor=labteal,urlcolor=labteal,pdftitle={Quantum Recurrence and Infinite-Lattice Dephasing from a Reciprocal C19 Action},pdfauthor={Greg D. Partin}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{\mathbb T}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\code}[1]{\texttt{\small #1}}
\title{\bfseries Quantum Recurrence and Infinite-Lattice Dephasing from a Reciprocal C19 Action\\[0.35em]
\large Quantitative finite returns, exact eight-tick revival, and the fixed-window infinite-volume limit in Lean 4}
\author{Greg D. Partin\\\small Emergent Physics Lab, Los Angeles, California, USA\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{December 28, 2026 \quad Version 1.0}
\begin{document}
\maketitle
\begin{abstract}
We formalize recurrence and loss of spatial overlap within the
positive-frequency free transverse tangent of the centered reciprocal
two-field C19 lattice action. At a strictly full-band-stable step,
every normalized finite periodic packet returns arbitrarily late.
An explicit finite upper bound for a return after any prescribed
cutoff counts distinct occupied reference-relative unit roots and
controls overlap relative to the reference mode's unit phase. The
same balanced spectral-edge pair and interior stable step that give
zero overlap on tick four give an exact componentwise revival on
tick eight, up to one common unit phase. On the infinite lattice,
the actual centered phase has an absolutely continuous pushforward
of normalized Haar measure; Riemann--Lebesgue then gives vanishing
spatial overlap for every continuous spectrum at a stable step.
A separately prepared nonzero spectrum has an unnormalized overlap
bound of $4/n$ at positive tick $n$. Conjugated, grid-normalized
periodic samples of the same continuous spectrum converge to the
infinite spatial overlap at each fixed tick. For nonzero initial
infinite overlap, there is one dephasing start time such that, on
every prescribed finite post-dephasing horizon, sufficiently large
periodic grids have normalized amplitude below $3/4$.
The results concern mathematical matter autocorrelation in the
specified free tangent sector, not physical decoherence,
detector probabilities, decay of packet mass, arbitrary nonlinear
dynamics, or a universal dephasing rate. Exact source pins and the
accepted LeanPool port support independent checking.
\end{abstract}
\section{Question and relation to earlier work}
The quantum recurrence theorem of Bocchieri and Loinger
\cite{bocchieri} provides the classical context for returns of
systems with an appropriate discrete spectrum. In an infinite
system, spread in a continuous spectrum may instead lead to loss of
overlap through phase cancellation. These are standard mathematical
phenomena, not new universal laws. The question here is whether both
appear in a single concrete discrete wave description derived from
the same unchanged native update, and whether one can identify
precisely the relationship between its periodic packets and its
infinite-lattice limit.

The accepted C19 periodic speed-limit development \cite{speed}
supplies the sharp four-tick orthogonalizing pair and its actual
spatial Parseval identity. The free-packet Ehrenfest development
\cite{ehrenfest} supplies the infinite-lattice Fourier synthesis
and native recurrence. The present Lean development combines these
providers with a quantitative recurrence argument, an exact
eight-tick revival, a native phase-measure theorem, and a controlled
finite-grid comparison. The role of each upstream provider is
separate: the finite torus sum is not replaced by an integral until
the sampling limit is proved.

\section{Shared native action and free transverse sector}
At each cubic-lattice site $i$ the fields
$\Psi_i,\chi_i\in\C^3$ evolve from two committed layers. The C19
neighbor stencil has six faces of weight 2 and twelve edges of weight
1 (the central site cancels in differences). Define
\begin{align*}
 (Lf)_i&=\sum_v w_v(f_i-f_{i+v}),&
 \rho_{\Psi,i}&=\norm{\Psi_i}^2,\quad
 \rho_{\chi,i}=\norm{\chi_i}^2,\\
 W_i&=\chi_i\times\Psi_i,& G_i&=(LW)_i,\quad H_i=(L\chi)_i.
\end{align*}
The C19Core v40.5 action uses $\chi_0=19$, $\kappa=19$ and equal
kinetic weights. Its directed-bond potential convention gives the
two reciprocal accelerations \cite{core}:
\begin{align*}
 A_{\Psi,i}
 &=-(\rho_{\Psi,i}+\rho_{\chi,i})\Psi_i
   -\frac{2}{19^2}G_i\times\overline{\chi_i},\\
 A_{\chi,i}
 &=-\left[\rho_{\Psi,i}
      +\frac{3(\rho_{\chi,i}-361)^5}{19^8}\right]\chi_i
   -\frac{2}{19^2}\overline{\Psi_i}\times G_i-2H_i .
\end{align*}
For either field $q$, the native centered step is
$q_{n+2}=2q_{n+1}-q_n+h^2 A(q_{n+1})$ with coordinate step $h$.
The action is not modified in this study.

Differentiation of the simultaneous two-field step about
$\Psi=0,\ \chi=(19,0,0)$ in transverse matter directions gives,
componentwise,
\begin{equation}
 u_{n+2}=(2-h^2(361+2L))u_{n+1}-u_n.                 \label{eq:step}
\end{equation}
The regulator first variation vanishes for that preparation; its
nonlinear force has not been removed. The native periodic provider
proves the transverse derivative, the recurrence and spatial
overlap, and the Ehrenfest provider proves the corresponding
infinite-lattice recurrence and synthesis.

With the Brillouin torus $\T^3=(\R/\Z)^3$, write
$c_j=\cos(2\pi x_j)$ for $x\in\T^3$. The centered squared rate is
\begin{equation}
 K(x)=361+\lambda(x)
 =409-8(c_0+c_1+c_2+c_0c_1+c_0c_2+c_1c_2).
 \label{eq:symbol}
\end{equation}
The stencil symbol satisfies $0\leq\lambda\leq64$. Its endpoints
are attained at the uniform mode and the checkerboard
$x=(1/2,1/2,0)$, which both occur on a period-four grid.
Consequently the band of squared rates is $[361,425]$.

For finite periodic packets the formal hypothesis is
\begin{equation}
 h>0,\qquad 425h^2<4 .                                 \label{eq:band}
\end{equation}
For infinite packets the exact formal hypothesis
\code{StableStep} is $h>0$ and $h^2 K(x)<4$ for every torus momentum
$x$. Equations \eqref{eq:symbol} and \eqref{eq:band} give a
sufficient strict full-band condition; the finite-to-infinite
comparison explicitly assumes both predicates. Under these
conditions the principal eigenphase satisfies
\begin{equation}
 \theta_h(x)=\arccos\bigl(1-h^2 K(x)/2\bigr)\in(0,\pi).
 \label{eq:phase}
\end{equation}
The periodic synthesis uses $e^{+\ii\theta_h}$ and the Ehrenfest
synthesis $e^{-\ii\theta_h}$. Lean connects the sign conventions
through conjugation of the very same centered characteristic root.
No continuum-time phase rule is imposed.

\section{Finite periodic recurrence with an explicit bound}
Let $P_L=(\Z/L\Z)^3$ with $L>0$, and let $J_L=P_L\times\{0,1\}$
index spatial modes and the two transverse components.
For complex amplitudes $a_j$ normalized by
$\sum_{j\in J_L}|a_j|^2=1$, set
$z_j=e^{\ii\theta_h(j)}$ and $p_j=|a_j|^2$.
The periodic Parseval readout is
\begin{equation}
 C_L(n)=\frac1{L^3}\sum_{i\in P_L}\sum_{s=0}^1
             \overline{u_{0,s}(i)}u_{n,s}(i)
       =\sum_{j\in J_L}p_j z_j^n .                    \label{eq:periodic}
\end{equation}
Unit root norms preserve the modal weights. The declaration
\code{periodic\_late\_return} states that, for every
$\varepsilon>0$ and cutoff $N\in\N$, some $n>N$ satisfies
$|C_L(n)-1|<\varepsilon$. Its proof derives a convergent subsequence
of the joint finite phase orbit, chooses two sufficiently close
samples with indices separated by more than $N$, and divides out
the earlier unit rotations. Equation \eqref{eq:periodic} transfers
the simultaneous phase return to the native matter overlap.

The stronger quantitative declaration \code{periodic\_quantitative\_revival}
does not impose closeness to phase 1 at the bounded return time.
Choose any reference mode $r\in J_L$, and define the finite set
\[
 D=\{z_j/z_r:\ a_j\ne0\},\qquad d=|D| .
\]
For every positive integer $q$ and $N\in\N$, Lean proves that there
exists $n$ with
\begin{equation}
 N<n\le (N+1)(2q+1)^{2d},\qquad
 |C_L(n)-z_r^n|\le \frac2q .                         \label{eq:return}
\end{equation}
In particular, the reverse triangle inequality gives
$|C_L(n)|\ge 1-2/q$. The native overlap comes within the stated
tolerance of the reference mode's unit phase, not necessarily of
the complex number 1. The reference mode is permitted even if it
is unoccupied; only nonzero amplitudes contribute to $D$.

The count in \eqref{eq:return} follows by placing the real and
imaginary coordinates of each of the $d$ distinct relative roots
in $2q+1$ cells of width at most $1/q$. There are
$B=(2q+1)^{2d}$ joint boxes. Among $B+1$ orbit samples taken
at ticks $(N+1)j$, $j=0,\ldots,B$, two have the same joint box.
Their index difference $n$ exceeds $N$, and each relative root
raised to the power $n$ differs from 1 by less than $2/q$.
The weighted sum in \eqref{eq:periodic} gives the stated
nonstrict tolerance. Grouping duplicate occupied roots is essential:
this bound counts distinct phases, not all grid sites or a
claimed uniform-in-volume recurrence time. It is a worst-case
existence bound, not a tight recurrence-time estimate.

\section{The same packet: zero at tick four, revival at tick eight}
The accepted periodic speed-limit theorem \cite{speed} excludes
zero normalized free matter overlap before tick four at every
strictly stable step in \eqref{eq:band}. It also constructs a
balanced pair on a period-four grid, with squared rates
$K_-=361$ and $K_+=425$, in separate transverse components, and
selects an interior step such that
\[
 \theta_+-\theta_-=\pi/4,\qquad
 \theta_\pm=\arccos(1-h^2K_\pm/2).
\]
Its normalized overlap is
\[
 C_4(n)=\tfrac12(e^{\ii n\theta_-}+e^{\ii n\theta_+})
      =e^{\ii n(\theta_-+\theta_+)/2}\cos(n\pi/8).
\]
At $n=4$ it vanishes. At $n=8$ the relative phase is $2\pi$,
so both modal amplitudes are multiplied by exactly the same unit
number $z=e^{8\ii\theta_-}$. Fourier synthesis gives the
componentwise statement
\begin{equation}
 u_{8,s}(i)=z\,u_{0,s}(i)
       \quad(i\in P_4,\ s=0,1),\qquad |z|=1 .
 \label{eq:revival}
\end{equation}
The declaration \code{orthogonal\_four\_revives\_eight} supplies
one common $h$ for both events and the single $z$ in
\eqref{eq:revival}. Thus the conclusion concerns the full prepared
field, not just an overlap approaching one. The event is not
claimed for arbitrary data or a universal first-revival tick.
The theorem selects an admissible step; it does not retune the
step between tick four and tick eight.

\section{Infinite lattice and the native phase measure}
Let $F:\T^3\to\C$ be a continuous spectrum in the infinite
Ehrenfest transverse sector. Let $u_n$ be the Fourier synthesis of
$F(x)e^{-\ii n\theta_h(x)}$ on $\Z^3$. Its site recurrence is
\eqref{eq:step}; its autocorrelation is the literal square-summable
site pairing
\begin{align}
 I(n)&=\sum_{i\in\Z^3}\overline{u_0(i)}u_n(i)\notag\\
     &=\int_{\T^3}|F(x)|^2 e^{-\ii n\theta_h(x)}\,d\mu(x),
             \label{eq:infinite}
\end{align}
where $\mu$ is normalized Haar measure. In particular
$I(0)=\sum_i |u_0(i)|^2=\int |F|^2\,d\mu$.
A nonzero continuous spectrum yields positive initial mass.
Vanishing of \eqref{eq:infinite} does not assert that this mass
decays.

Merely proving that $\theta_h$ is not constant is insufficient for
dephasing. The decisive declaration \code{native\_phase\_map\_ac}
establishes
\begin{equation}
 (\theta_h)_*\mu\ \ll\ da,                             \label{eq:ac}
\end{equation}
where $da$ is Lebesgue measure on $\R$. Here the notation means that
every Lebesgue-null phase set has Haar-null preimage. We explain
why this is a property of the native phase, rather than a presumed
smooth density.

Fix the two transverse Brillouin coordinates $y=(y_1,y_2)$ and vary
the first coordinate $t\in\R/\Z$. Put
\[
 b(y)=1+\cos(2\pi y_1)+\cos(2\pi y_2),\qquad
 A_h(t,y)=1-\tfrac12 h^2 K(t,y).
\]
The exact derivative of the phase in turns is
\begin{equation}
 \partial_t\theta_h(t,y)
   =\frac{8\pi h^2\sin(2\pi t)\,b(y)}
           {\sqrt{1-A_h(t,y)^2}} .                   \label{eq:derivative}
\end{equation}
The stable-step hypothesis keeps the denominator strictly positive.
The one-dimensional cosine map sends the Haar measure to an
absolutely continuous measure by its two monotone branches.
It follows, using Fubini and the zero measure of singleton cosine
values, that $b(y)\ne0$ for almost every transverse pair. On such
a fiber the two open half intervals $(0,1/2)$ and $(1/2,1)$ have
strictly nonzero fixed-sign derivative. Change of variables shows
that a Lebesgue-null phase set has null preimage on each half.
The endpoints and the exceptional fibers have measure zero, and
Fubini gives \eqref{eq:ac}. This proof uses the actual stencil
coefficient in \eqref{eq:derivative}; a generic nonconstant phase
would not suffice.

For a measurable, nonnegative integrable weight $w$, the finite
weighted pushforward $(\theta_h)_*(w\mu)$ is absolutely continuous
with respect to $(\theta_h)_*\mu$ and hence to Lebesgue measure.
Radon--Nikodym and Riemann--Lebesgue imply
\[
 \int_{\T^3} w(x)e^{-\ii n\theta_h(x)}\,d\mu(x)
   \longrightarrow 0 \quad(n\to\infty).
\]
This is the general integral theorem
\code{native\_spectral\_weight\_dephases}.
Taking $w=|F|^2$ and applying the proved Parseval identity
\eqref{eq:infinite} yields \code{infinite\_overlap\_dephases}:
$I(n)\to0$ for every continuous $F$ at a strictly stable step.
Neither theorem asserts a universal decay rate.
The source imports the Radon--Nikodym and Riemann--Lebesgue
developments from the pinned Mathlib, rather than restating them
as new results.

\section{A quantitative, independently prepared infinite witness}
A special continuous spectrum is chosen as
$F(x)=\sqrt{|\partial_t\theta_h(x)|}$ with the derivative from
\eqref{eq:derivative}. It is nonzero: for example at $t=1/4$ and
$y=(0,0)$ the derivative is strictly positive, and continuity
implies a neighborhood of positive spectral weight.
For this preparation the inner integral on each half interval is
exactly an integral of the absolute phase derivative multiplied
by the centered phase exponential. Its derivative has a fixed
sign on each half. The fundamental theorem of calculus turns
each integral into a unit-phase endpoint difference divided by
$n$, with magnitude at most $2/n$ for natural $n>0$.
Summing the two halves and integrating over the remaining normalized
Haar coordinates gives
\begin{equation}
 |I(n)|\le 4/n\qquad(n>0).                              \label{eq:rate}
\end{equation}
This bound is for the \emph{unnormalized} spatial overlap of that
particular spectrum. Dividing by its nonzero mass would change
the constant. The joint witness
\code{native\_infinite\_dephasing\_witness} chooses the specific
stable step $h=1/25$, proves positive initial mass, the native
recurrence at every tick and site, and loss of overlap.
The specially weighted spectrum and the periodic balanced pair
are distinct preparations; they are not asserted to be the same
history. Equation \eqref{eq:rate} is not claimed for every spectrum.

\section{The finite-to-infinite bridge and escape of revivals}
For positive integer $L$, sample the same continuous spectrum at
$\T^3$ grid points $x_k=k/L$, $k\in P_L$. In the periodic mode
array, put $a_{(k,0)}=F(x_k)$ in the first transverse component
and $a_{(k,1)}=0$ in the second.
These raw amplitudes generally do not have unit spectral mass.
The periodic overlap used for the comparison is the conjugate
of the native overlap divided by the number of spatial modes:
\begin{align}
 P_L(n)
 &=\overline{\frac{1}{L^3}\,
     C_L(n;\,a)}\notag\\
 &=\frac1{L^3}\sum_{k\in P_L}|F(x_k)|^2
     e^{-\ii n\theta_h(x_k)} .                         \label{eq:grid}
\end{align}
Here $C_L(n;\,a)$ denotes the literal periodic spatial readout
in \eqref{eq:periodic} for the raw amplitude array, without
its unit-mass assumption. The additional factor $1/L^3$ in
\eqref{eq:grid} is spectral grid quadrature, not a second
spatial-overlap convention. The conjugation aligns the two
Fourier signs. Lean proves equality of the finite and infinite
squared rates at each grid momentum.

At every fixed $n$, the integrand in \eqref{eq:infinite} is
continuous on the compact torus. Haar quadrature converges.
The proof translates the finite grid average by an arbitrary
torus shift, splits the shift into a grid translation and a
subcell shift at distance at most $1/L$, reindexes the grid
translation, bounds the residual difference uniformly by uniform
continuity, and integrates over Haar measure.
This proves \code{sampled\_overlap\_tendsto}:
\begin{equation}
 P_L(n)\longrightarrow I(n)\quad(L\to\infty)
 \quad\text{for each fixed }n.
 \label{eq:limit}
\end{equation}
A finite union of the eventual estimates proves convergence
uniformly over the integer ticks $0,\ldots,H$ for every fixed
finite horizon $H$.

If $I(0)\ne0$, then $P_L(0)\ne0$ for all sufficiently large $L$.
Normalize each by its own initial mass:
$R_L(n)=P_L(n)/P_L(0)$ and $R_\infty(n)=I(n)/I(0)$.
The limit $R_\infty(n)\to0$ gives a start tick $T$ after which
$|R_\infty(n)|<1/2$. For every fixed finite horizon $H$,
the normalized comparison error is eventually less than $1/4$
at every tick $n\le H$. Thus
\begin{equation}
 \exists T\in\N\ \forall H\in\N\
 \exists L_0\ \forall L\ge L_0\
 \forall n\in[T,H]\cap\N:\quad |R_L(n)|<3/4 .
 \label{eq:escape}
\end{equation}
The Lean statement \code{sampled\_revival\_escapes} uses positive
periods of the form $L+1$, equivalently all sufficiently large
positive periods. The crucial quantifier order is that $T$ is
chosen once for the spectrum and stable step, while the required
period may depend on the chosen finite horizon $H$.
The theorem excludes near-unit revival on each such post-dephasing
window for sufficiently large grids. It does not assert decay
on any particular finite grid for all time, monotonicity across
grid sizes, or convergence on a horizon that grows with the grid.
For every sufficiently fine fixed grid with nonzero mass the
normalized finite periodic packet still obeys the return theorem.
The two conclusions are compatible because their limits and
quantifiers are different.

\section{Checked statements, references and scope}
The accepted project card names the following five main results,
all in namespace \code{C19Recurrence}. Additional declarations
establish the phase measure, special witness, and underlying transfers.

\begin{center}
\small
\begin{tabular}{@{}p{0.52\linewidth}p{0.43\linewidth}@{}}
\toprule
Main declaration & Exact role \\
\midrule
\code{periodic\_quantitative\_revival} & Eq.~\eqref{eq:return}; phase-aligned return bound \\
\code{orthogonal\_four\_revives\_eight} & One stable step, tick four zero, tick eight identity \\
\code{infinite\_overlap\_dephases} & Eq.~\eqref{eq:infinite} tends to zero for continuous spectra \\
\code{sampled\_overlap\_tendsto} & Eq.~\eqref{eq:limit}; dimensional grid factor and conjugation \\
\code{sampled\_revival\_escapes} & Eq.~\eqref{eq:escape}; post-dephasing finite horizon threshold \\
\bottomrule
\end{tabular}
\end{center}

The immutable owner proof is
\href{https://github.com/gpartin/LeanQuantumRecurrenceDerivation/tree/7694e1138e22cc9a1cb4679e0617f6d92a237369}{7694e1138e22cc9a1cb4679e0617f6d92a237369}.
Its Lean toolchain is 4.36.0 and its direct provider pins are:
\begin{itemize}
 \item \href{https://github.com/gpartin/C19Core/tree/c4cc12f3c6b4e99cc7c6a2ce7bc9d0134d7729b7}{C19Core c4cc12f3c6b4e99cc7c6a2ce7bc9d0134d7729b7}.
 \item \href{https://github.com/gpartin/LeanQuantumSpeedLimitDerivation/tree/b1d48f215dc5f649bb2c41dc993bbb6c33948c09}{Speed-limit b1d48f215dc5f649bb2c41dc993bbb6c33948c09}.
 \item \href{https://github.com/gpartin/LeanEhrenfestDerivation/tree/049346ea26f5c6586df445a10e1ab30d898239d9}{Ehrenfest 049346ea26f5c6586df445a10e1ab30d898239d9}.
\end{itemize}
The source includes \code{lake-manifest.json};
run \code{python -X utf8 verify.py} from the pinned checkout in
the compatible toolchain. The independently hosted LeanPool port
was accepted in \href{https://github.com/LeanPool/lean-pool/pull/1747}{PR \#1747},
at merge
\href{https://github.com/LeanPool/lean-pool/tree/a2e60558956de285c7ee8f2ca9de5902e7717ca2/LeanPool/C19QuantumRecurrence}{a2e60558956de285c7ee8f2ca9de5902e7717ca2}.
The verified project card records the stability conditions and
the actual statements; the port reuses the prior periodic
speed-limit and Ehrenfest formalizations. No numerical simulation
is needed for these mathematical claims.

\textbf{Limitations.} These results concern the free transverse
tangent and complex spatial matter autocorrelation. They do not
prove physical decoherence, environment-induced collapse, detector
frequencies, loss of total packet mass, an arbitrary nonlinear
return or dephasing theorem, an SI-calibrated physical time,
or a universal quantitative decay law for continuous spectra.
The finite recurrence bound may grow rapidly with distinct
occupied roots. The bridge is a fixed-window convergence result,
not a coupled long-time/large-volume limit.

\textbf{Availability, disclosure and license.}
The owner Lean source retains the MIT license. This manuscript is
CC BY-NC-ND 4.0. Greg D. Partin directed the research;
AI-assisted drafting, formalization, verification and downstream
port used ChatGPT/Codex; exact model versions were not recorded.
Lean establishes the stated model consequences, not empirical
validation or independent journal peer review.

\end{document}